\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{\usepackage{mlmodern}}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={The Exact One-Half Threshold for Arbitrary-Capacity Bottleneck Multiple Subset Sum},
  pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\OPT}{OPT}
\newcommand{\BMKP}{\textnormal{\textsc{bmkp}}}
\newcommand{\MSSP}{\textnormal{\textsc{mssp}}}
\newcommand{\NMTS}{\textnormal{\textsc{nmts}}}

\title{The Exact One-Half Threshold for Arbitrary-Capacity\\
Bottleneck Multiple Subset Sum\thanks{This work was produced within the Bolzano project (\url{https://bolzano.app}), using AI systems for mathematical research and manuscript preparation. The listed authors contributed to the project and the preparation of this release. The manuscript received only limited human checking.}}
\author{Mat\v{e}j Kripner \qquad V\'{a}clav Rozho\v{n} \qquad Robert \v{S}\'{a}mal\\[0.4em]
Martin \v{S}indel\'{a}\v{r} \qquad Adri\'{a}n Z\'{a}me\v{c}n\'{i}k}
\date{}

\usepackage{xcolor}

\definecolor{BolzanoInk}{HTML}{24445C}
\hypersetup{colorlinks=true,linkcolor=BolzanoInk,citecolor=BolzanoInk,
  urlcolor=BolzanoInk,pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},pdflang={en-US}}
\let\BolzanoBibliography\thebibliography
\renewcommand{\thebibliography}[1]{\BolzanoBibliography{#1}\raggedright}
\begin{document}
\maketitle

\begin{abstract}
In bottleneck multiple subset sum, items with weights are packed into
knapsacks with capacities, possibly leaving items unpacked, so as to
maximize the minimum load. For identical capacities the best possible
approximation ratio is $2/3$, and Chen et al.\ asked whether $2/3$ is also
achievable for arbitrary capacities. We show that it is not: for arbitrary
capacities we give a $1/2$-approximation using
$O(n\log(n+1)+m\log(m+1))$ arithmetic and comparison operations for $n$
items and $m$ knapsacks, and prove that no fixed ratio above
$1/2$ is achievable unless $\mathsf P=\mathsf{NP}$. We also give a short
proof of the classical $1/2$ guarantee of Friesen and Langston for unit
profits.
\end{abstract}

\section{Introduction}

\subsection{Background and the source problem}

Packing as much material as possible and ensuring that every container
receives a substantial amount are different objectives. The latter leads
to \emph{bottleneck multiple subset sum}: each item has a nonnegative
weight, each knapsack has a capacity, and disjoint subsets of items are
assigned to maximize the smallest total load. Items may remain unpacked.
The objective is an absolute load, not a fraction of the receiving
knapsack's capacity. For identical capacities, Caprara, Kellerer, and
Pferschy~\cite{caprara-kellerer-pferschy} established the exact
polynomial-time approximation threshold $2/3$, under
$\mathsf P\ne\mathsf{NP}$.

Allowing different capacities changes which combinations of items can be
assigned to which knapsacks. Chen et al.~\cite{chen-et-al} study the more
general bottleneck multiple knapsack problem, where profits and weights
are independent. Their Theorems~2--3 give a
$(1/2-\varepsilon)$-approximation for arbitrary capacities and hardness
above $1/2$, already with unit profits. Their published concluding
Section~7 then asks whether the special case with profit equal to weight
retains the identical-capacity guarantee:

\begin{question}[Chen et al., {\cite[Section~7, p.~60:18]{chen-et-al}}]
Is a $2/3$-approximation achievable for bottleneck multiple subset sum when
the knapsack capacities are arbitrary?
\end{question}

The same discussion asks the following separate question.

\begin{question}[Chen et al., {\cite[Section~7, p.~60:18]{chen-et-al}}]
Does arbitrary-capacity unit-profit \BMKP{} admit a polynomial-time
$1/2$-approximation?
\end{question}

These questions have different histories. The unit-profit problem is the
older problem of maximizing the minimum number of pieces in unequal
bins. Friesen and Langston~\cite{friesen-langston} already proved a
$1/2$ guarantee with zero additive loss using a first-fit-decreasing
implementation, together with hardness of every larger ratio with zero
additive loss. The unit-profit proof below is an alternative elementary
argument for that known result. The main subject of this note is the
first question, for profits equal to weights.

\subsection{Contribution}

The arbitrary-capacity threshold for bottleneck \MSSP{} is $1/2$.
The two parts of this assertion are proved separately.
\begin{enumerate}
\item Theorem~\ref{thm:mssp-algorithm} gives a $1/2$-approximation using
$O(n\log(n+1)+m\log(m+1))$ arithmetic and comparison operations and
$O(n+m)$ space on rational inputs, with no $\varepsilon$ loss.
\item Theorem~\ref{thm:mssp-hardness} excludes every fixed ratio greater
than $1/2$, unless $\mathsf P=\mathsf{NP}$; the real-ratio extension is
made explicit in Corollary~\ref{cor:threshold}. In particular, the
$2/3$ guarantee in the first question cannot hold for arbitrary capacities.
Corollary~\ref{cor:near-uniform} shows that this obstruction persists when
both the capacities and the item weights have arbitrarily small relative
spread.
\end{enumerate}

The algorithm separates the two ways a knapsack can receive half a target
load $T$. A single item of weight at least $T/2$ suffices, but may fit only some
knapsacks. A maximum bipartite matching assigns as many such items as
possible. The unmatched knapsacks are filled using only items of weight
less than $T/2$; adding these items until a load first reaches $T/2$ keeps
the load below $T$. Thus, if all
capacities are at least $T$, sufficient total small-item weight can fill
the unmatched knapsacks without violating capacity.

More precisely, if $q_T$ is the maximum matching size and $W_T$ is the
total small-item weight, the sufficient condition is
\[
 T\le B_{\min},\qquad W_T\ge(m-q_T)T.
\]
An optimal assignment itself certifies this inequality at $T=\OPT$:
choose one big item in every knapsack containing one, and count the small
weight in the other knapsacks. The neighborhoods in the matching graph
are nested by item weight. Scanning the items from heaviest to lightest
and assigning each fitting item to the largest unused capacity computes
the maximum matching size for every suffix in one pass. The item classes
change only at the $O(n)$ breakpoints $2w_i$. With the strict-small
convention, these give intervals $(a,b]$ on which the certificate is
linear in $T$ and its largest feasible value is attained. Prefix sums and
the suffix matching sizes therefore find the largest certified rational
target in linear time after sorting. Neither denominator scaling nor a
general matching algorithm is required.
For example, capacities $5,8$ and weights $6,2,2,1$ certify $T=5$.
The big item $6$ is assigned to capacity $8$, while the small items
have total weight $5$; two weight-$2$ items already raise the other
knapsack past $T/2$.

The hardness proof uses a different aspect of heterogeneous capacities:
they encode prescribed pair sums. A balanced Numerical Matching with
Target Sums instance~\cite[Problem~SP17, p.~224]{garey-johnson} is embedded
using low weights $A+x_i$, high weights $A+D+y_i$, and capacities
$2A+D+b_j$. An assignment above a suitable threshold must use exactly
two items per knapsack. High--high pairs do not fit; counting then forces
one low and one high item in every knapsack. Equality of total weight and
total capacity forces every pair to meet its prescribed sum. A large
common offset makes the no-instance/yes-instance ratio arbitrarily close
to $1/2$. This proves hardness within the profit-equals-weight subclass,
which does not follow merely from hardness for unrestricted profits.
The common offset can also make all capacities, and separately all item
weights, arbitrarily close in relative terms. Thus the change from the
identical-capacity threshold is already present under arbitrarily small
capacity variation; it does not require very large and very small
knapsacks in the same instance.

Section~\ref{sec:unit-profit} gives the short sorted-block argument
for the classical unit-profit endpoint
(Theorem~\ref{thm:unit-profit}). Its prefix-count proof explains why
$\lceil\OPT/2\rceil$ items can be placed in every knapsack after sorting
both capacities and weights. The matching certificate and
numerical-matching reduction establish the main \MSSP{} threshold.

\subsection{Related work and the role of the objective}

\emph{Covering problems.} Maximizing the minimum load is the covering
counterpart of scheduling and bin packing. In machine covering, all jobs
must be assigned to machines without capacities and the minimum completion
time is maximized; Deuermeyer, Friesen and Langston analyzed the LPT rule
\cite{deuermeyer-friesen-langston}, and Woeginger gave a PTAS
\cite{woeginger}. In bin covering, one maximizes the number of bins whose
load reaches a common threshold; Assmann, Johnson, Kleitman and Leung
introduced the problem \cite{assmann-et-al}, and Jansen and Solis-Oba gave
an asymptotic FPTAS \cite{jansen-solis-oba}. Bottleneck multiple subset
sum differs from both: every knapsack has an upper capacity, items may be
discarded, and the guarantee concerns the worst knapsack.

\emph{Max-sum packing.} The max-sum version of multiple subset sum has a different approximation
landscape. Caprara, Kellerer, and Pferschy give a PTAS for identical
capacities~\cite{caprara-kellerer-pferschy} and, in a companion paper,
for different capacities~\cite{caprara-different}. Chekuri and
Khanna~\cite{chekuri-khanna} extend the PTAS conclusion to multiple
knapsack with independent profits and weights. These schemes maximize
total packed profit. Losing the contents of one knapsack can cause a
small relative loss in that total and still destroy a minimum-load
guarantee, so these theorems do not settle the bottleneck question.

\emph{Fair allocation.} The max-min objective also appears in fair allocation. Bansal and
Sviridenko~\cite{bansal-sviridenko} study allocation with resource values
that may depend on the recipient, without the individual weight-capacity
constraints used here. Hummel~\cite[arXiv version, Theorem~4.5 and Lemma~6.4]{hummel}
obtains algorithmic $2/5$ maximin-share guarantees for hereditary and
budget-constrained valuations, using sufficiently accurate polynomial-time
valuation oracles. With a common capacity and common item
profits, the maximin-share benchmark agrees with the bottleneck optimum,
explaining its connection to identical-capacity \BMKP{}. With different
budgets, each agent's maximin share is a separate benchmark and should
not be identified with the common optimum considered here.
Rohwedder, Rouhani, and Wennmann~\cite{rohwedder-et-al} instead impose a
single global budget on allocation costs in their Budgeted Santa Claus
problem. That budget constraint is also distinct from imposing a
separate load bound on every knapsack.

Against this background, the result here supplies the exact $1/2$
endpoint for arbitrary-capacity \MSSP{} and transfers the hardness
threshold into this restricted subclass. For general profits, the
$(1/2-\varepsilon)$ algorithm of Chen et al. uses rounding and
configuration and assignment linear programs~\cite[Section~5 of the
full version]{chen-et-al}; the equality of profit and weight makes the
simple matching-and-filling certificate possible here.

\section{Models and notation}

Let $I$ be a finite item set and let $K=\{1,\ldots,m\}$ be the knapsack set,
where $m\ge1$.
Item $i$ has nonnegative weight $w_i$ and nonnegative profit $p_i$; knapsack
$j$ has nonnegative capacity $B_j$.  A feasible assignment consists of pairwise disjoint
sets $S_j\subseteq I$ such that
\[
  \sum_{i\in S_j}w_i\le B_j\qquad(j\in K).
\]
Its bottleneck value is $\min_j\sum_{i\in S_j}p_i$, and $\OPT$ denotes the
maximum such value.

For a maximization problem, an algorithm has approximation ratio
$\alpha\in[0,1]$ if it always returns a feasible solution of value at least
$\alpha\OPT$.  Arithmetic inputs are binary-encoded rationals.

In the \emph{unit-profit} model, $p_i=1$ for every item, so the value is
$\min_j|S_j|$.  In bottleneck \MSSP{}, $p_i=w_i$, so the value is the minimum
assigned load. All algorithms below work directly with rational input.
An arithmetic or comparison operation on these numbers counts as one
operation in the stated running times; their bit costs are discussed
separately. No bound on the magnitudes of the weights or capacities is
assumed.

\section{Multiple subset sum: half-certifiable targets}

Fix a target $T>0$.  Call item $i$ \emph{small} if $w_i<T/2$ and
\emph{big} otherwise.  Let $W_T$ be the total weight of the small items.
Form a bipartite graph $G_T$ whose left side consists of the big items and
whose right side consists of the knapsacks; join item $i$ to knapsack $j$ when
$w_i\le B_j$.  Let $q_T$ be the size of a maximum matching in $G_T$.

\begin{definition}
A target $T$ is \emph{half-certifiable} if
\[
  T\le B_{\min}
  \qquad\text{and}\qquad
  W_T\ge(m-q_T)T.
\]
\end{definition}

\begin{lemma}\label{lem:cert-pack}
Given a half-certifiable target $T$ and a maximum matching in $G_T$, one
can construct in $O(n+m)$ further operations an assignment of load at
least $T/2$ in every knapsack.
\end{lemma}

\begin{proof}
Assign the big items of a maximum matching in $G_T$ to their matched
knapsacks.  Each of the $q_T$ matched knapsacks already has load at least
$T/2$.  There remain $r=m-q_T$ knapsacks and small items of total weight at
least $rT$.

Process the remaining knapsacks in any order, adding unused small items until
the load first reaches $T/2$.  The final load is strictly less than $T$, since
the last item has weight less than $T/2$; hence it fits because
$T\le B_{\min}$.  Each completed knapsack consumes less than $T$ small-item
weight.  More explicitly, after completing $k<r$ of the unmatched
knapsacks, at most $kT$ has been consumed, so at least
\[
 rT-kT=(r-k)T\ge T
\]
small-item weight remains.  The next knapsack therefore reaches $T/2$.
This invariant proves that the process cannot run out of items.
\end{proof}

\begin{lemma}\label{lem:opt-cert}
The optimum value $O=\OPT$ of a positive-valued \MSSP{} instance is
half-certifiable.
\end{lemma}

\begin{proof}
Fix an optimal assignment.  Necessarily $O\le B_{\min}$.  Let $K'$ be the set
of knapsacks containing an assigned item of weight at least $O/2$. Selecting one
such item from each knapsack in $K'$ gives a matching in $G_O$, so
$q_O\ge|K'|$.  Every item assigned to a knapsack outside $K'$ is small, and
each such knapsack has load at least $O$.  Disjointness of the assigned sets
therefore gives
\[
 W_O\ge(m-|K'|)O\ge(m-q_O)O.
\]
Thus $O$ satisfies both certificate inequalities.
\end{proof}

\begin{lemma}[All suffix matchings]\label{lem:suffix-matching}
Suppose positive item weights $w_1\le\cdots\le w_n$ and capacities
$B_1\le\cdots\le B_m$ are sorted. For each $i\in\{1,\ldots,n+1\}$,
let $q_i$ be the maximum number of items from the suffix
$w_i,\ldots,w_n$ that can be assigned injectively to fitting knapsacks,
where $q_{n+1}=0$. All $q_i$ can be computed in $O(n+m)$ operations.
A maximum matching for any selected suffix can be recovered within the
same bound.
\end{lemma}

\begin{proof}
Scan the items from $n$ down to $1$. Maintain a pointer to the largest
unused capacity. If the current item fits that capacity, assign it there
and advance the pointer to the next smaller capacity. Otherwise skip
the item. Record the number of assignments after every step.

We prove by induction that the recorded number is $q_i$. The claim holds
for the empty suffix. Suppose the already processed suffix has maximum
matching size $q$. If the next item fits the largest unused capacity,
the scan constructs a matching of size $q+1$. Adding one item increases
the maximum matching size by at most one, so this is optimal. If no
capacity remains, the matching already has the maximum possible size
$m$. In the remaining case the current item does not fit the largest
unused capacity. Every previously processed item is at least as heavy,
so none of the processed items fits any of the unused capacities.
Only the $q$ occupied capacities can be used by a matching of the new
suffix, and the existing matching attains this upper bound.

Each item is examined once and each capacity is used at most once.
Rerunning the scan on a specified suffix records the required item--knapsack
pairs.
\end{proof}

\begin{lemma}[Exact rational target search]\label{lem:find-target}
After sorting the weights and capacities, the largest positive
half-certifiable target can be found in $O(n+m)$ arithmetic and comparison
operations, or one can determine that no such target exists.
\end{lemma}

\begin{proof}
If $B_{\min}=0$, no positive target is certified. Otherwise discard
zero-weight items and retain the positive weights in their sorted order as in
Lemma~\ref{lem:suffix-matching}. Compute the suffix matching sizes $q_i$
and prefix sums $P_j=\sum_{i=1}^j w_i$, including $P_0=0$.

Form the distinct sorted breakpoints
\[
 \{0,B_{\min}\}\cup\{2w_i:0<2w_i<B_{\min}\}.
\]
Consecutive breakpoints $a<b$ give intervals $(a,b]$ partitioning
$(0,B_{\min}]$. Throughout such an interval, an item is small precisely
when $2w_i\le a$: indeed, there is no breakpoint strictly between $a$
and $b$, and an item with $2w_i=b$ is still big at $T=b$. Thus the
small items form a fixed prefix, say of length $j$, and
\[
 W_T=P_j,\qquad q_T=q_{j+1}\qquad(a<T\le b).
\]
If $q_{j+1}=m$, the interval contributes the certified target $b$.
Otherwise its largest certified target is
\begin{equation}\label{eq:target-candidate}
 c=\min\left\{b,\frac{P_j}{m-q_{j+1}}\right\},
\end{equation}
provided $c>a$; if $c\le a$, the interval contains no certified target.
The right endpoint convention ensures that every nonempty feasible
portion has a largest element.

There are at most $n+1$ intervals. A monotone pointer through the sorted
weights identifies all their prefix lengths in total $O(n)$ operations;
each candidate then requires constant work. Returning the largest
contributing candidate gives the asserted maximum. All values are
computed exactly as rational numbers.
\end{proof}

\begin{theorem}\label{thm:mssp-algorithm}
For $n$ items and $m\ge1$ knapsacks, arbitrary-capacity bottleneck \MSSP{}
admits a $1/2$-approximation using
$O(n\log(n+1)+m\log(m+1))$ arithmetic and comparison operations and
$O(n+m)$ space. The number of operations is independent of the magnitudes
of the rational input values, and the bit complexity is polynomial in
the input length.
\end{theorem}

\begin{proof}
If $B_{\min}=0$, return the empty assignment. Otherwise sort the weights
and capacities, retaining original item and knapsack indices, and apply
Lemma~\ref{lem:find-target}. If no positive target is half-certifiable,
then $\OPT=0$ by Lemma~\ref{lem:opt-cert}, and the empty assignment
suffices.

Let $T^*$ be the largest target found when one exists. Its certificate
and Lemma~\ref{lem:cert-pack} imply that a positive-valued assignment
exists. Consequently Lemma~\ref{lem:opt-cert} applies and gives
$T^*\ge\OPT$. Recover a maximum matching for the suffix of items with
$2w_i\ge T^*$ using Lemma~\ref{lem:suffix-matching}, and greedily fill
the unmatched knapsacks as in Lemma~\ref{lem:cert-pack}. The resulting
value is at least $T^*/2\ge\OPT/2$.

Sorting takes the stated number of comparisons. Prefix sums, suffix
matching, interval optimization, matching reconstruction, and filling
all take $O(n+m)$ further operations and space. Apart from multiplication
or division by two, the rational numbers used are input values, sums of
at most $n$ input weights, or such sums divided by an integer at most $m$.
Their numerators and denominators have polynomial bit length in the
binary input length. Exact arithmetic and comparisons therefore give
polynomial bit complexity as well.
\end{proof}

\section{Hardness above one half for multiple subset sum}

We use Numerical Matching with Target Sums, a strongly NP-complete problem
listed by Garey and Johnson~\cite[Appendix~A, Problem~SP17, p.~224]{garey-johnson}.  An instance consists of
positive integers
\[
 x_1,\ldots,x_q,\qquad y_1,\ldots,y_q,
 \qquad b_1,\ldots,b_q,
\]
and asks whether there are permutations $\pi,\sigma$ of $[q]$ such that
\[
 x_{\pi(j)}+y_{\sigma(j)}=b_j\qquad(j\in[q]).
\]
A yes-instance necessarily satisfies
$\sum_i x_i+\sum_i y_i=\sum_j b_j$, but this equality is not part of the
standard input promise.  For the reduction below, preprocess an unequal-sum
instance to the fixed balanced no-instance
\[
 X=(1,1),\qquad Y=(1,1),\qquad (b_1,b_2)=(1,3).
\]
Both sides have total sum four, while the target one cannot be expressed as
a sum of two positive integers.  Equal-sum instances are left unchanged.
Thus the preprocessed instance is balanced and has the same yes/no answer.

\begin{lemma}\label{lem:parameters}
For every fixed rational $\alpha\in(1/2,1]$ and every positive integer $U$,
there are positive integers $A,D=O_\alpha(U)$ such that
\[
 D>U,\qquad A-D>3U,\qquad
 \frac{A+D+U}{2A+D}<\alpha.
\]
\end{lemma}

\begin{proof}
Choose a rational $\rho\in(0,1)$ with
$(1+\rho)/(2+\rho)<\alpha$.  Let
$\beta=\alpha-(1+\rho)/(2+\rho)>0$ and choose an integer constant
\[
 C>\max\left\{\rho^{-1},\frac4{1-\rho},
                  \frac1{\beta(2+\rho)}\right\}.
\]
Set $A=C(U+1)$ and $D=\lceil\rho A\rceil$.  Then $D>U$ and
$A-D\ge(1-\rho)A-1>3U$.  Moreover,
\[
 \frac{A+D+U}{2A+D}
 \le \frac{(1+\rho)A+(U+1)}{(2+\rho)A}
 =\frac{1+\rho}{2+\rho}+\frac1{C(2+\rho)}<\alpha.
\]
Both parameters are linear in $U$, with constants depending only on
$\alpha$.  Since $\rho$ and $C$ are hard-coded constants for fixed
$\alpha$, the binary lengths of $A$ and $D$ are $O_\alpha(\log U)$.
\end{proof}

\begin{theorem}\label{thm:mssp-hardness}
For every fixed rational $\alpha\in(1/2,1]$, arbitrary-capacity bottleneck
\MSSP{} has no polynomial-time $\alpha$-approximation unless
$\mathsf P=\mathsf{NP}$.
\end{theorem}

\begin{proof}
Take a balanced \NMTS{} instance obtained by the preprocessing above and set
\[
 U=\max\{x_i,y_i,b_j:i,j\in[q]\}.
\]
Choose $A,D$ from Lemma~\ref{lem:parameters}.  Construct $q$ knapsacks and
$2q$ items.  For each
$x_i$ create a low item of weight $A+x_i$; for each $y_i$ create a high item
of weight $A+D+y_i$.  Knapsack $j$ has capacity
\[
 B_j=2A+D+b_j.
\]
Profits equal weights.  Put
\[
 T=2A+D+\min_j b_j,
 \qquad H=A+D+U.
\]
The parameter choice gives $H<\alpha T$.

If the \NMTS{} instance is positive, match the low and high items representing
a pair $x_i+y_k=b_j$ and place them in knapsack $j$.  Every knapsack is filled
exactly to capacity, so its load is at least $T$.  The smallest capacity is
$T$, hence $\OPT=T$.

Suppose conversely that some feasible assignment gives every knapsack load
strictly greater than $H$.  Every item has weight at most $H$, so each
knapsack contains at least two items.  Three items cannot fit: each weighs at
least $A$, while
\[
 3A>2A+D+U\ge\max_j B_j
\]
by $A-D>3U$.  Thus every knapsack contains exactly two items and, because
there are $2q$ items, every item is used.

No two high items fit together, since
$2A+2D>2A+D+U\ge\max_jB_j$.  If $p_{LL},p_{LH},p_{HH}$ count the three pair
types, this first shows $p_{HH}=0$.  Use of all $q$ low and $q$ high items
also gives
\[
 2p_{LL}+p_{LH}=q=2p_{HH}+p_{LH}.
\]
Therefore $p_{LL}=p_{HH}=0$, and every knapsack contains one low and one high
item.

The total item weight equals
\[
 q(2A+D)+\sum_i x_i+\sum_i y_i
 =q(2A+D)+\sum_j b_j
 =\sum_j B_j.
\]
All items are used and no capacity is exceeded, so every knapsack is filled
exactly.  If knapsack $j$ contains the items associated with $x_i$ and $y_k$,
exact filling yields $x_i+y_k=b_j$.  These pairs solve the \NMTS{} instance,
so every assignment of value greater than $H$ induces an \NMTS{} solution.

Consequently, in a negative \NMTS{} instance every assignment has value at
most $H$, whereas in a positive instance the optimum is $T$ and
$H<\alpha T$.  An $\alpha$-approximation would distinguish the two cases in
polynomial time.
\end{proof}

\begin{corollary}[Arbitrarily small heterogeneity]\label{cor:near-uniform}
Fix $\gamma>0$ and a rational $\alpha\in(1/2,1]$. Unless
$\mathsf P=\mathsf{NP}$, no polynomial-time $\alpha$-approximation exists
even on instances with $2m$ positive-weight items and $m$ positive-capacity
knapsacks satisfying
\[
 \frac{B_{\max}}{B_{\min}}<1+\gamma,
 \qquad
 \frac{w_{\max}}{w_{\min}}<1+\gamma.
\]
\end{corollary}

\begin{proof}
In Lemma~\ref{lem:parameters}, choose the fixed rational $\rho$ small
enough that also $\rho<\gamma/2$, and increase the fixed integer $C$ so
that also $C>2/\gamma$. All inequalities used in
Theorem~\ref{thm:mssp-hardness} remain valid. Its reduction already uses
exactly two items per knapsack. Since $A=C(U+1)$ and
$D=\lceil\rho A\rceil$, the capacity ratio satisfies
\[
 \frac{B_{\max}}{B_{\min}}
 \le\frac{2A+D+U}{2A+D}
 =1+\frac{U}{2A+D}
 <1+\frac1{2C}<1+\gamma.
\]
Every item has weight at least $A$ and at most $A+D+U$, so
\[
 \frac{w_{\max}}{w_{\min}}
 \le1+\frac{D+U}{A}
 \le1+\rho+\frac{U+1}{A}
 =1+\rho+\frac1C<1+\gamma.
\]
The same yes/no gap therefore proves the claim on the restricted
instances.
\end{proof}

\begin{corollary}\label{cor:threshold}
Unless $\mathsf P=\mathsf{NP}$, the optimal polynomial-time approximation
threshold for arbitrary-capacity bottleneck \MSSP{} is exactly $1/2$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:mssp-algorithm} attains $1/2$, while
Theorem~\ref{thm:mssp-hardness} excludes every fixed larger rational ratio.
If an algorithm guaranteed any fixed real ratio $\gamma>1/2$, then choosing
a rational $\alpha\in(1/2,\min\{\gamma,1\}]$ would contradict the theorem.
\end{proof}

\section{A short alternative proof for unit profits}
\label{sec:unit-profit}

Under unit profits, \BMKP{} is the max--min cardinality packing problem
studied by Friesen and Langston~\cite{friesen-langston}.  For unequal bin
capacities they gave a polynomial-time FFD implementation with absolute
ratio $1/2$, and proved that no larger ratio with zero additive loss is
possible unless $\mathsf P=\mathsf{NP}$.  The sorted-block proof below is
different and particularly short.

Order the capacities and item weights as
\[
 B_1\le\cdots\le B_m,
 \qquad
 a_1\le\cdots\le a_n.
\]
For an integer $q\ge0$ with $mq\le n$, the \emph{$q$-block assignment} gives
knapsack $r$ the items of ranks $(r-1)q+1,\ldots,rq$.  Prefix sums test its
feasibility in $O(m)$ time.  The $0$-block is the empty assignment.

\begin{lemma}[Prefix exchange]\label{lem:block}
For an integer $q\ge1$, if a unit-profit instance has a feasible assignment of value at least
$2q-1$, then its $q$-block assignment is feasible.
\end{lemma}

\begin{proof}
Delete items from the reference assignment until each knapsack contains
exactly $2q-1$ items.  Denote the resulting pairwise disjoint item sets by
$O_1,\ldots,O_m$, indexed in nondecreasing order of capacity.

Run the block algorithm greedily.  Immediately before it fills knapsack $r$,
exactly $q(r-1)$ items have been removed.  The union
$O_1\cup\cdots\cup O_r$ originally contains $r(2q-1)$ items, so at least
\[
 r(2q-1)-q(r-1)=r(q-1)+q>r(q-1)
\]
of them remain.  Hence some $O_s$ with $s\le r$ still contains at least $q$
items.  Choose any $q$ of those items.  Their total weight is at most $B_s$,
and therefore at most $B_r$.  The greedy block consists of the $q$ lightest
remaining items, so its total weight is no larger.  Thus knapsack $r$ is
filled feasibly.  The argument applies at every step.
\end{proof}

\begin{theorem}\label{thm:unit-profit}
There is a polynomial-time $1/2$-approximation for unit-profit \BMKP{}
with arbitrary capacities.
\end{theorem}

\begin{proof}
Test all block sizes $q=0,1,\ldots,\lfloor n/m\rfloor$ and return the largest
feasible one, say $Q$.  Let $T=\OPT$.  If $T=0$, the claim is immediate.
Otherwise $T$ is a positive integer, $mT\le n$, and
\[
 q^*=\lceil T/2\rceil\le T\le\lfloor n/m\rfloor.
\]
Thus $q^*$ is among the tested values.  Since $2q^*-1\le T$,
Lemma~\ref{lem:block} shows that the $q^*$-block assignment is feasible.
Consequently $Q\ge q^*\ge T/2$.

After sorting and computing prefix sums, all block tests together take
$O(n+m)$ arithmetic and comparison operations: there are at most
$\lfloor n/m\rfloor+1$
values of $q$, each tested on $m$ knapsacks.  The total running time is
$O(n\log n+m\log m)$ arithmetic and comparison operations.  With
binary-encoded rational weights and capacities, every prefix sum has
polynomial bit length, so the bit complexity is polynomial as well.
\end{proof}

\begin{corollary}[A posteriori certificate]
The returned value satisfies $Q\le\OPT\le2Q$.
\end{corollary}

\begin{proof}
The lower bound follows from feasibility.  If $Q<\lfloor n/m\rfloor$, then
the $(Q+1)$-block assignment is infeasible.  The contrapositive of
Lemma~\ref{lem:block}, with $q=Q+1$, yields $\OPT<2Q+1$, hence
$\OPT\le2Q$ because $\OPT$ is integral.  If $Q=\lfloor n/m\rfloor$, the item
count itself gives
$\OPT\le\lfloor n/m\rfloor=Q$.
\end{proof}

\begin{example}\label{ex:unit-tight}
Take capacities $10,10$ and four unit-profit items of weights $4,4,6,6$.
Pairing a $4$ with a $6$ in each knapsack gives optimum value two.  The
two-block assignment instead uses blocks $(4,4)$ and $(6,6)$ and is
infeasible, whereas the one-block assignment is feasible.  Thus the algorithm
can return one when the optimum is two.
\end{example}

\section{Concluding remarks}

Chen et al.\
\cite[Section~7, p.~60:18]{chen-et-al} also ask for a
$(2/3-\varepsilon)$-approximation when the number of distinct capacities
is bounded by a constant. The reduction above uses a potentially growing
number of capacity values and therefore does not settle that question.

\end{document}